\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm]{geometry}
\usepackage{booktabs,graphicx,caption,placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Neighborhood-flip ants on Lie groups: periodic highways, compact recurrence, and limits of inference},pdfauthor={T. daesaka}}
\allowdisplaybreaks[2]

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\title{Neighborhood-flip ants on Lie groups:\\ periodic highways, compact recurrence, and limits of inference}
\author{T. daesaka}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study a discrete-time, two-color walker on a continuous topological group. At a visited group element, the walker reads a binary field, flips a translated identity neighborhood, and right-multiplies by one of two fixed elements. Unlike a lattice ant, the flip may affect a continuum of points. We derive a necessary and sufficient parity criterion for eventual periodic read words, allowing a finite certificate whenever the period product escapes compact sets. For \(\SL(2,\mathbb R)\cong\SU(1,1)\) and its central quotient, every integer \(p\ge2\) occurs as the least period of a mixed-color escaping read word under suitable choices of generators. The construction yields both hyperbolic and parabolic period products with the same first generator, neighborhood, and entire binary read sequence, demonstrating a limit of inverse inference. On compact groups, old geometric contacts cannot be eliminated; under an explicit boundary-avoidance hypothesis, a purely periodic read word must have even least period. An additional square-root condition extends this obstruction to eventual periodicity. A rational fixed-generator example provides 19 certified radius windows with 11 distinct least periods, including nonzero transients. Simulations on \(\SU(3)\) and \(\PSU(3)\) exhibit contact rates close to a Haar-measure reference at larger radii but not at smaller ones. The results distinguish algebraic escape, geometric recurrence, and observable parity without assuming statistical mixing.
\end{abstract}

\section{Introduction}
A Langton ant is an elementary deterministic walker whose local color determines its turn and whose visit changes that color. The original construction appeared in the study of artificial life by Langton \cite{langton1986}. Its computational complexity was investigated by Gajardo, Moreira and Goles \cite{complexity2002}; extensions to planar graphs and symbolic dynamics were developed in \cite{generalized2001,symbolic2003}, and higher-dimensional lattice variants were studied by Dorbec and Gajardo \cite{flies2008}. In particular, Gajardo's symbolic projection relates constraints on read words to group relations \cite{symbolic2003}, and one-dimensional ant models already exhibit separately studied periods and transients \cite{onedim2004}. The use of graph structure, group words and binary symbolic projections therefore predates the present work.

Here we study a related but different model, which we call a \emph{neighborhood-flip ant}. The state of the moving head is an element of a continuous group, and a visit flips an entire translated open neighborhood. There is no tessellation or finite alphabet of spatial cells; the two moves act by group multiplication. The model is inspired by the local read--write feedback of Langton's ant, but is not asserted to be equivalent to the classical ant, or to the graph-based extensions in the cited literature. In particular, the color field is defined on the group itself, not on a quotient by a stabilizer unless explicitly specified.

Our main question is how recurrence and escape of group products constrain the binary read sequence. We first give an exact parity formulation with transient words (Section~\ref{sec:periods}), then establish an effective finite verification method for certain escaping products in linear groups (Section~\ref{sec:escape}). Section~\ref{sec:construction} constructs every mixed-color period length on a noncompact rank-one group with either linear or logarithmic projected escape. Section~\ref{sec:compact} gives compact-group obstructions. Section~\ref{sec:inverse} examines which group information can be inferred from read sequences, including central and infinitesimal ordering effects. Section~\ref{sec:numerics} reports exact fixed-generator certificates and finite numerical experiments. The distinction between exact theorems and exploratory numerics is maintained throughout.

We do not claim priority for the general use of group words in ant dynamics. The contribution examined here is the continuous neighborhood-flip rule, its period certification and recurrence consequences, and the explicit constructions and counterexamples for this rule. The comparison with prior literature is preliminary; an exhaustive novelty assessment is outside the scope of this work.

\section{The neighborhood-flip model}\label{sec:model}
Let \(G\) be a Hausdorff topological group with identity \(e\). Let \(U\) be a symmetric open neighborhood of \(e\), meaning \(U^{-1}=U\), and fix \(A_0=A,A_1=B\in G\). A configuration is \((g,c)\), where \(g\in G\) and \(c:G\to\Ftwo\) is a binary field. With \(\chi=\mathbf1_U\), define
\begin{equation}\label{eq:rule}
 b_t=c_t(g_t),\qquad
 c_{t+1}(x)=c_t(x)+\chi(g_t^{-1}x),\qquad
 g_{t+1}=g_t A_{b_t}.
\end{equation}
Color addition is modulo two. Unless stated otherwise, \(g_0=e\) and \(c_0\equiv0\). The field may be discontinuous at neighborhood boundaries; membership in the open set is the exact rule. At finite time its black set is the symmetric difference of finitely many translates of \(U\).

Iterating the color update gives
\begin{equation}\label{eq:read}
 b_t=\sum_{i<t}\chi(g_i^{-1}g_t)
     =\sum_{i<t}\chi(A_{b_i}A_{b_{i+1}}\cdots A_{b_{t-1}})
     \quad\text{in }\Ftwo.
\end{equation}
Thus the read history is determined by return tests of suffix products. This identity gives a straightforward finite-history implementation; no discretization of \(G\) is needed. It also makes clear why commutative products depend on symbol counts whereas noncommutative products may depend on order.

Two families of neighborhoods used below are
\begin{align}
 d_N(g,h)&=\norm{g-h}_F/\sqrt{N}, &&g,h\in\SU(N),\label{eq:chordal}\\
 D(g,h)&=\norm{g^{-1}h-I}_F/\sqrt{2}, &&g,h\in\SL(2,\mathbb R).\label{eq:relative}
\end{align}
In each case \(U_\epsilon\) is the strict sublevel set at the identity. Here \(\norm{\cdot}_F\) is the Frobenius norm. The first is a bi-invariant chordal distance. The second is a continuous left-invariant symmetric proximity, because for real determinant-one two-by-two matrices \(\norm{M^{-1}-I}_F=\norm{M-I}_F\). We do not assume it satisfies the triangle inequality. Its sublevel sets have compact closure. The standard unitary conjugacy between \(\SL(2,\mathbb R)\) and \(\SU(1,1)\) transports this model to the latter; for example, the change of basis \(2^{-1/2}\left(\begin{smallmatrix}1&i\\1&-i\end{smallmatrix}\right)\) maps the real representation to the form preserving \(\operatorname{diag}(1,-1)\). Frobenius norms are unchanged by this change of basis.

For \(\PSL(2,\mathbb R)\cong\PSU(1,1)\) we use \(\min_{\sigma=\pm1}\norm{\sigma g^{-1}h-I}_F/\sqrt{2}\). For \(\PSU(N)\) we minimize \eqref{eq:chordal} over the scalar center. These choices are explicit and should not be confused with a canonical Riemannian metric on every group.

\section{An exact criterion for eventual periodicity}\label{sec:periods}
Write a candidate infinite word as \(u w^\infty\), where \(u\) has length \(s\ge0\) and \(w=w_0\cdots w_{p-1}\) has length \(p\ge1\). Products taken along this prescribed word are denoted by \(g_t\), independently of whether the word is a valid autonomous read history. Let \(S\) be the product of \(u\), \(P=A_{w_0}\cdots A_{w_{p-1}}\), and \(Q_j=A_{w_0}\cdots A_{w_{j-1}}\) for \(0\le j<p\), with \(Q_0=e\). Set \(H_i=S^{-1}g_i\) for \(i<s\). Then
\begin{equation}\label{eq:positions}
 g_{s+kp+j}=SP^kQ_j.
\end{equation}
Define the following quantities in \(\Ftwo\):
\begin{align}
 a_j &=\sum_{i<j}\chi(Q_i^{-1}Q_j),\nonumber\\
 F_j(x)&=\sum_{i<s}\chi(H_i^{-1}xQ_j),&
 C_j(x)&=\sum_{i<p}\chi(Q_i^{-1}xQ_j).\label{eq:FC}
\end{align}

\begin{theorem}[Periodic-word criterion]\label{thm:criterion}
The word \(u w^\infty\) is the autonomous read history from the all-white state if and only if the prefix \(u\) is valid and, for every \(0\le j<p\),
\begin{align}
 w_j&=a_j+F_j(e),\label{eq:base}\\
 C_j(P^n)&=F_j(P^n)+F_j(P^{n-1})\quad(n\ge1).\label{eq:parity}
\end{align}
If \(w\) is primitive (not a repetition of a shorter word), \(p\) is the least eventual read period.
\end{theorem}
\begin{proof}
For a candidate position at time \(s+kp+j\), the past consists of the prefix, earlier complete blocks, and the earlier portion of the current block. By left translation and \eqref{eq:positions}, the corresponding parity is
\begin{equation}\label{eq:blockread}
 a_j+F_j(P^k)+\sum_{n=1}^k C_j(P^n).
\end{equation}
It equals \(w_j\) for \(k=0\) exactly when \eqref{eq:base} holds. Differences of consecutive values in \(k\), taken modulo two, vanish exactly when \eqref{eq:parity} holds. This proves necessity. Conversely, the stated conditions force every prescribed read to agree with \eqref{eq:read}; induction on time gives the autonomous trajectory. A primitive infinite repeated word has no smaller eventual period.
\end{proof}

The test for \(s=0\) is particularly simple: every prior complete block must contribute even parity at every phase. This criterion counts all past contacts, not only those with the immediately preceding block.

\section{Finite certification and the period product}\label{sec:escape}
\begin{definition}
An escaping highway is an eventually periodic read word for which the period product \(P\) has powers leaving every compact subset of \(G\) as \(k\to+\infty\). We specify the drift geometry or projection when quoting an escape speed.
\end{definition}

\begin{theorem}[Finite certificate for escape]\label{thm:finite}
Suppose \(\overline U\) is compact and \(P^n\) leaves every compact set. There exists an integer \(K\ge1\) such that, for the candidate \(u w^\infty\), all individual contacts between blocks separated by at least \(K\), and all prefix-to-tail contacts at block number \(k\ge K\), are absent. If such a \(K\) is known, validity of the finite word \(u w^{K+1}\) implies validity of the infinite word.
\end{theorem}
\begin{proof}
Each contact in \eqref{eq:FC} implies \(P^n\in Q_iUQ_j^{-1}\) or \(P^n\in H_iUQ_j^{-1}\). The union of the closures of all these finitely many sets is compact. For sufficiently large \(n\), none contains \(P^n\). Hence \(C_j(P^n)=F_j(P^n)=0\) for \(n\ge K\). The finite word tests \eqref{eq:base} and \eqref{eq:parity} through \(n=K\); for \(n>K\) the two sides vanish. Apply Theorem~\ref{thm:criterion}.
\end{proof}
If \(P^q=e\), an alternative finite test works: validate \(2q\) blocks after the prefix. Their positions repeat twice, so every neighborhood flip cancels and the full configuration after these blocks is the one at their start. This also applies when the period product is the identity. No compactness assumption is required for this finite-order test.

\subsection{Linear groups and escape type}
For a closed subgroup of \(\SL(d,\mathbb R)\) or \(\SL(d,\mathbb C)\), the powers of a period product have the following elementary classification. If all eigenvalues have modulus one and \(P\) is semisimple (diagonalizable over \(\mathbb C\)), their closure is compact. If its spectral radius \(r>1\), its operator norm is at least \(r^n\). Otherwise all eigenvalues have modulus one, since \(\det P=1\); a nontrivial Jordan block of largest length \(h+1\) gives \(\norm{P^n}_{\mathrm{op}}\ge c n^h\) for some \(c>0\) and all sufficiently large \(n\). These last two cases leave every compact set. Explicit bounds follow from the Jordan decomposition. For example, for a proximity ball giving \(\norm{x}_{\mathrm{op}}\le L\) for \(x\in U\), every contact implies \(\norm{P^n}_{\mathrm{op}}\le L M\), where \(M\) is the maximum of the finite products \(\norm{Q_i}_{\mathrm{op}}\norm{Q_j^{-1}}_{\mathrm{op}}\) and \(\norm{H_i}_{\mathrm{op}}\norm{Q_j^{-1}}_{\mathrm{op}}\). If \(r>1\), choosing \(r^K>LM\) is sufficient.

In the ambient symmetric space \(\SL(d,\mathbb R)/\mathrm{SO}(d)\) (or the complex unitary counterpart), take the distance normalization given by the Euclidean norm of the log singular values. Products on the left and right by fixed matrices alter the displacement from a basepoint by a bounded amount. The singular values of \(P^n\), in decreasing order, satisfy
\[
 \log\sigma_i(P^n)=n\log|\lambda_i|+O(\log n).
\]
Indeed, applying the Jordan bound to exterior powers gives this estimate first for the sums of the largest \(i\) log singular values and then for their differences. Consequently spectral radius greater than one gives linear projected escape; unit-modulus eigenvalues with a nontrivial Jordan block give \(\Theta(\log n)\) displacement, by the polynomial lower and upper bounds and the determinant condition. The semisimple unit-modulus case is bounded. These statements concern the ambient symmetric space of the chosen closed linear representation, not arbitrary intrinsic metrics or non-linear covering groups.

\subsection{Explicit horizon in rank one}\label{sec:horizon}
Let \(G=\SL(2,\mathbb R)\) or its central quotient, with \(U_\epsilon\) from \eqref{eq:relative}. Write \(o=i\) in the upper half-plane of curvature \(-1\), and use the usual fractional-linear action. The elementary identity
\[
 \cosh\dist_{\mathbb H}(o,go)=\tfrac12\norm{g}_F^2
\]
follows by substituting \(go\) in the hyperbolic distance formula (equivalently using singular values). If two centers are in proximity at \(\epsilon\le E\), their projected distance is less than \(\arcosh((1+E)^2)\), by the Frobenius triangle inequality applied to the relative matrix, with the appropriate sign in the quotient.

For \(|\tr P|>2\), set \(\ell=2\arcosh(|\tr P|/2)\), the translation length of \(P\) on its hyperbolic axis. Put
\[
 M=\max\bigl(\{\cosh\dist_{\mathbb H}(o,Q_j o):j<p\}
          \cup\{\cosh\dist_{\mathbb H}(o,H_i o):i<s\}\bigr).
\]
The triangle inequality and the translation length give
\[
 \dist_{\mathbb H}(Xo,P^nQ_jo)\ge n\ell-2\arcosh M
 \quad(X=Q_i\text{ or }H_i).
\]
Since \(\cosh(2\arcosh M+\arcosh((1+E)^2))\le4M^2(1+E)^2\), it suffices to take the first \(K\ge1\) with
\begin{equation}\label{eq:horizon}
 \cosh(K\ell)>4M^2(1+E)^2.
\end{equation}
With rational matrices, \(M\), \(\cosh\ell=(\tr P)^2/2-1\), and the recursion for \(\cosh(n\ell)\) are rational, so the horizon can be found without rounding. The projected drift speed is \(\ell/p\): distance from the axis is bounded at the finitely many phases, and translating by \(P^k\) moves the axis by \(k\ell\).

For \(|\tr P|=2\) and \(P\ne\pm I\), write \(P=\pm(I+N)\) with \(N^2=0\), \(N\ne0\). Then \(\norm{P^n}_F^2=2+n^2\norm{N}_F^2\). Any proximity in a block at lag \(n\) forces \(\norm{P^n}_F^2<8M^2(1+E)^2\), using \(\norm{X^{-1}}_F=\norm{X}_F\) and submultiplicativity. The same finite certificate therefore works with a polynomial, rather than exponential, horizon.

\section{Arbitrarily prescribed mixed-color period lengths}\label{sec:construction}
We now construct escaping words of every least period length; the generators may depend on that length. A stronger neighborhood formulation separates the construction from the particular numerical proximity convention.

\begin{theorem}[Every length, two escape types]\label{thm:all}
Let \(G=\SL(2,\mathbb R)\) or \(\PSL(2,\mathbb R)\), and let \(p=m+1\ge2\). For any neighborhood basis at the identity consisting of symmetric relatively compact open sets, there exist a neighborhood from the basis and elliptic generators \(A,B_H,B_U\) such that both \((A,B_H)\) and \((A,B_U)\), with that same neighborhood, give the read word
\[
 (0^m1)^\infty.
\]
The least period is \(p\). The first period product is hyperbolic, the second parabolic. For the hyperbolic construction \(B_H\) can be chosen conjugate to \(A^{-1}\). The same conclusions apply in the respective \(\SU(1,1)\) representations.
\end{theorem}
\begin{proof}
Let \(R_\theta\) denote the usual rotation matrix. For \(m\ge2\), first shrink an open neighborhood of the identity so its closure misses a finite set, using regularity of the Lie group, and choose a basis neighborhood \(U\) inside it whose closure avoids all nonidentity powers of the order-\(m\) rotation represented by \(\theta_0=2\pi/m\) in the full group or \(\theta_0=\pi/m\) in the quotient. For \(m=1\) take any basis neighborhood. In the quotient work with its full inverse image, compact after closure since the central quotient is finite. Choose a rotation \(A=R_\theta\) with \(\theta=\theta_0+\alpha/m\), \(\alpha>0\) sufficiently small (use \(\theta_0=0\) for \(m=1\)). Continuity gives
\begin{equation}\label{eq:first}
 A^m\in U,\qquad A^j\notin U\quad(1\le j<m).
\end{equation}
Here and below membership for quotient elements is interpreted through the quotient map. Choose \(\alpha\) nonzero so \(\sin\theta\sin(m\theta)\ne0\). Let \(L\) exceed the maximum Frobenius norm on the lifted compact set \(\overline U\).

For any word \(0^m1\), the phase products are \(Q_j=A^j\), which are orthogonal. Thus
\[
 \norm{Q_i^{-1}P^nQ_j}_F=\norm{P^n}_F.
\]
If \(\norm{P^n}_F>L\) for every \(n\ge1\), no interblock contact is possible. Within a block, \eqref{eq:first} and symmetry ensure no contact before phase \(m\), when precisely the phase-zero point is in proximity. The criterion of Theorem~\ref{thm:criterion} gives the desired autonomous word.

For the hyperbolic product let \(J=\operatorname{diag}(q,q^{-1})\), \(B_H=J A^{-1}J^{-1}\), \(q>1\). Direct multiplication yields
\[
 \tr(A^mB_H)=2\cos(m\theta)\cos\theta
 +(q^2+q^{-2})\sin(m\theta)\sin\theta .
\]
As \(q\to\infty\) the absolute trace is unbounded. Choose \(q\) so the spectral radius of \(P_H=A^mB_H\) exceeds \(\max(1,L)\). Then \(\norm{P_H^n}_F>L\) for all positive \(n\); both generators are elliptic.

For the parabolic construction choose a shear \(P_U=\left(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\right)\) with \(b>0\) and \(\sqrt{2+b^2}>L\), before choosing the small \(\alpha\) above, and put \(B_U=A^{-m}P_U\). In the real lift, \(\tr B_U=\pm(2\cos\alpha-b\sin\alpha)\). For sufficiently small positive \(\alpha\) its absolute value is strictly less than two, hence \(B_U\) is elliptic. The fixed shear gives \(\norm{P_U^n}_F=\sqrt{2+n^2b^2}>L\). Both constructions use the same \(A,U\), and the word contains a single one in each block, so it is primitive.
\end{proof}

In particular the theorem works for sufficiently small balls of any compatible left-invariant Riemannian distance, not just the Frobenius proximity; the radius and generators are chosen together. It does not assert the same set of radius windows for different distances. Nor does it assert arbitrarily many periods for one fixed pair of generators.

For the Frobenius model a concrete choice is \(\epsilon=1/m\), \(\theta=\theta_0+\alpha/m\) with \(\alpha\) small, and \(b=4\). For \(m\ge2\), the nearest distinct powers of the unperturbed order-\(m\) rotation have proximity at least \(2\sin(\pi/(2m))>1/m\), also in the quotient. Hence the strict exclusions in \eqref{eq:first} survive a sufficiently small perturbation; the last power approaches the identity (or its central lift). The hyperbolic construction may use \(|\tr P_H|>4(1+\epsilon)\). The parabolic choice has \(\sqrt{2+16n^2}>\sqrt{2}(1+\epsilon)\) for \(n\ge1\). Exact rational examples can be obtained using \(t=\tan(\theta/2)\in\mathbb Q\), so that \(\cos\theta=(1-t^2)/(1+t^2)\) and \(\sin\theta=2t/(1+t^2)\); the strict inequalities leave a nonempty open parameter range. Supplementary scripts construct and check 100 hyperbolic and 100 parabolic examples (each group, each \(p=2,\dots,51\)) using rational arithmetic. The analytic theorem has no period upper bound.

The parabolic and hyperbolic projected escape laws differ although the read words agree exactly. At phase \(j\) the prefix \(Q_j\) fixes \(o\), so the parabolic displacement is \(2\arsinh(kb/2)\), compared with \(k\ell+O(1)\) for the hyperbolic case. Figure~\ref{fig:escape} illustrates a particular pair of certificates.
\begin{figure}[!tbp]
 \centering\includegraphics[width=.85\linewidth]{figures/same_word_escape.pdf}
 \caption{Projected distances at block endpoints for the rational period-5 construction in \(\SL(2,\mathbb R)\), using the same rotation and \(\epsilon=1/4\) but different second generators. Both read words are \((00001)^\infty\). Distances are displayed numerically; the period is certified by exact inequalities.}
 \label{fig:escape}
\end{figure}

\section{Compact recurrence and parity obstructions}\label{sec:compact}
\subsection{Geometric memory of an arbitrary trajectory}
The following statement is independent of the deterministic rule.

\begin{theorem}[Old contacts on compact groups]\label{thm:memory}
Let \(G\) be compact and \(U\) a symmetric open identity neighborhood. For every infinite sequence \((g_t)\) there is a finite index \(T\) such that, for all \(t>T\), some \(i\le T\) satisfies \(g_i^{-1}g_t\in U\). Moreover, there is an integer \(M=M(U)\) such that the number of unordered near pairs among the first \(N\) centers obeys
\begin{equation}\label{eq:memory}
 C_N:=\sum_{0\le i<t<N}\chi(g_i^{-1}g_t)
 \ge \frac{N^2}{2M}-\frac N2.
\end{equation}
Here the sum is over ordinary integers.
\end{theorem}
\begin{proof}
Take an open identity neighborhood \(V\) with \(V^{-1}V\subset U\). By compactness finitely many left translates of \(V\) cover \(G\); disjointify this cover into \(M\) parts. Any two centers in a part are in proximity. Select the first visiting time of each part that is ever visited; their maximum \(T\) is finite. This proves the old-contact assertion. If \(n_a\) centers fall in part \(a\), then the number of near pairs is at least \(\sum_a n_a(n_a-1)/2\). Apply Cauchy--Schwarz and \(\sum_a n_a=N\).
\end{proof}
Consequently no fixed lag bound eliminates all geometric contacts on a compact group. This does not prove that the minimum sufficient memory of the binary parity process is infinite: multiple old contacts can cancel. For small chordal balls on \(\SU(3)\), finite smooth coordinate covers yield \(M=O(\epsilon^{-8})\), reflecting the real dimension eight.

\subsection{Even-period obstruction}
\begin{theorem}[Pure periodic words]\label{thm:even}
Suppose a pure periodic word \(w^\infty\) is realized from the all-white state, and that the closure \(K=\overline{\langle P\rangle}\) of the cyclic subgroup is compact. Assume \(Q_i^{-1}Q_j\notin\partial U\) for all \(i,j<p\). Then \(p\) is even.
\end{theorem}
\begin{proof}
With no prefix, \eqref{eq:parity} says \(C_j(P^n)=0\) for all \(n\ge1\). Positive powers of \(P\) recur to the identity in its compact cyclic closure. At the identity the indicators in \(C_j\) are locally constant by the boundary assumption; hence \(C_j(e)=0\). Sum over \(j\): diagonal terms equal one, and off-diagonal terms occur in symmetric pairs. Thus \(0=\sum_j C_j(e)=p\) in \(\Ftwo\).
\end{proof}

For finite-order \(P\) one may omit the boundary assumption by testing the exact return \(P^q=e\). For continuous one-parameter radius families, for a fixed candidate word and generators the excluded radii at the identity form a finite set.

\begin{theorem}[Eventual periodic words]\label{thm:eventual}
Let \(u w^\infty\) be realized and \(K=\overline{\langle P\rangle}\) be compact. Suppose every indicator defining \(C_j,F_j\) is locally constant on \(K\) at each integral power of \(P\). Suppose there exists \(z\in K\) with \(z^2=P^{-1}\) at which every indicator of \(F_j\) is locally constant on \(K\). Then \(p\) is even.
\end{theorem}
\begin{proof}
Let \(C(x)=\sum_j C_j(x)\), \(F(x)=\sum_j F_j(x)\) in \(\Ftwo\). Symmetry of \(U\) implies \(C(x)=C(x^{-1})\). The positive powers are dense in \(K\), including when the cyclic subgroup has finite order. Local constancy at integral powers extends \eqref{eq:parity} to every \(n\in\mathbb Z\), since \(F(P^{n-1})\) uses a neighboring power. Accordingly
\[
 F(P^n)+F(P^{n-1})=C(P^n)=C(P^{-n})
 =F(P^{-n})+F(P^{-n-1}).
\]
The value \(G(n)=F(P^n)+F(P^{-n-1})\) is independent of \(n\). At \(n=0\) it equals \(C(e)=p\) modulo two. By density, choose an integral power \(P^n\) in a sufficiently small neighborhood of \(z\) so that both it and \(P^{-n-1}\) are in the constant neighborhood of \(F\) at \(z\), using \(z^{-1}P^{-1}=z\). Their sum is zero. Thus \(p\) is even.
\end{proof}
A connected compact cyclic closure has the required square root: for a matrix group the closure is a compact abelian Lie group, and its connected component when the whole closure is connected is a torus. In the Frobenius-radius setting, for fixed candidates and a selected square root, failure of the local-constancy hypotheses is confined to at most countably many radii. This does not give an unconditional prohibition for all eventual words on every compact group; nonconnected closures lacking the square root and boundary hits are not decided by this proof.

More generally, with compact \(K\), the right-minus-left side of \eqref{eq:parity} is the parity function
\[
 C_j(x)+F_j(x)+F_j(xP^{-1}),\quad x\in K .
\]
If an open region of \(K\) has value one, some positive power lies in it and the candidate is invalid. If the function vanishes off indicator discontinuities and the actual powers avoid those discontinuities, the candidate passes the infinite part of the test. For \(\SU(3)\), the cyclic closure lies in a maximal torus. This suggests a torus-cell and arithmetic boundary analysis; we do not establish a complete decision algorithm.

\section{Observable geometry and limits of inference}\label{sec:inverse}
\subsection{First-return tests and inverse generators}
The first black read, if any, is at the time
\begin{equation}\label{eq:firstreturn}
 m_A(U)=\min\{n\ge1:A^n\in U\}.
\end{equation}
Before that time all moves are \(A\), and all earlier suffix powers avoid \(U\). At time \(m_A\) exactly the suffix of length \(m_A\) is in \(U\), so the read is black. If the set is empty, the entire read word is zero, independently of \(B\).

\begin{lemma}[Inverse-generator control]\label{lem:inverse}
If \(B=A^{-1}\) and \(m=m_A(U)<\infty\), the all-white word is \((0^m1^m)^\infty\), of least period \(2m\).
\end{lemma}
\begin{proof}
On the list \(e,A,\ldots,A^m\), no distinct indices at separation less than \(m\) are in proximity; the endpoint pair is. This holds even if the endpoints coincide. Ascending the list gives \(m\) zero reads, then a black read at \(A^m\) and black reads at the previously visited interior indices on the way back. After \(2m\) moves the position is \(e\). During that block the two endpoint centers and each twice-visited interior center have flipped the colors at every position on the list an even number of times. Other points need not have returned to their initial colors, but the same trajectory visits only this list, so the read block repeats. The word is primitive.
\end{proof}

Arbitrarily small neighborhoods distinguish a compact cyclic closure, where every neighborhood is returned to, from a product whose positive powers leave compact sets, for which some neighborhood is never returned to. In rank one this separates elliptic recurrence from nontrivial parabolic or hyperbolic escape. It requires the ideal first-return function, not finite data for one radius.

\begin{proposition}[Nonidentifiability even over all radii]\label{prop:nonident}
In the real two-by-two Frobenius model and its central quotient, there exist a hyperbolic and a parabolic first generator whose inverse-generator read words coincide at every radius and at every time.
\end{proposition}
\begin{proof}
Choose
\[
 A_H=\operatorname{diag}(2,1/2),\qquad
 A_U=\begin{pmatrix}1&\sqrt5/2\\0&1\end{pmatrix},
 \qquad B_H=A_H^{-1},\quad B_U=A_U^{-1}.
\]
For each, \(D(I,A)=\sqrt{5/8}\), with the same value in the quotient since the trace is positive. The respective squared proximities of positive powers are
\[
 \tfrac12[(2^n-1)^2+(2^{-n}-1)^2],
 \qquad 5n^2/8.
\]
Both increase strictly for \(n\ge1\). Thus for \(0<\epsilon\le\sqrt{5/8}\) the word is all zero, whereas for larger radii it is \((01)^\infty\) by Lemma~\ref{lem:inverse}. All observations agree. However, in the all-zero regime the projected displacements are \(2t\log2\) and \(2\arsinh(t\sqrt5/4)\), respectively.
\end{proof}
Together with Theorem~\ref{thm:all}, this supplies both an all-radius degeneracy and a mixed-period degeneracy. The latter holds for the same first generator and fixed neighborhood. Binary reads therefore cannot universally recover the escape law, even within one specified group.

\subsection{Central quotients and threshold spectroscopy}
Let \(\pi:G\to G/Z\) be a central quotient and let the lifted neighborhood be \(U=\pi^{-1}(U_0)\) for an open neighborhood \(U_0\) in the quotient. Equation~\eqref{eq:read} depends only on projected suffix products. If the generators in the lift are changed by central factors \(A\mapsto z_0 A\), \(B\mapsto z_1B\), the projected word and trajectory are unchanged and the lifted positions satisfy
\[
 g'_t=z_0^{N_0(t)}z_1^{N_1(t)}g_t,
\]
where \(N_b(t)\) counts reads of \(b\) before time \(t\). This is an exact equivalence. Ordinary group neighborhoods can distinguish lifts. For example, with \(A=\omega I\), \(B=A^{-1}\), \(\omega=e^{2\pi i/3}\), and \(0<\epsilon\le\sqrt3\), the SU(3) chordal word is \((000111)^\infty\), whereas the PSU(3) word is \((01)^\infty\). It is a controlled test, not universal reconstruction of a center. Likewise dynamics generated in a subgroup depends only on the restriction of proximity to that subgroup; a larger ambient group is not generally identifiable.

For a radius family and a fixed realized prefix on an open interval of radii, the positions up through the next read are fixed. Equation~\eqref{eq:read} yields a step function whose discontinuities in the interval are precisely the proximity thresholds having odd multiplicity. Even multiplicities cancel. For example, if the prefix is \(01\) and \(D(e,B)<\epsilon\), the third read is \(1+\mathbf1[D(e,AB)<\epsilon]\) modulo two. This detects a threshold within the interval. One must verify that the prefix is realized throughout; assigning arbitrary formal words is a different, controlled experiment.

\subsection{Infinitesimal order sensitivity}
For the compact chordal model let \(A=\exp(\delta X)\), \(B=\exp(\delta Y)\) with \(X,Y\in\mathfrak{su}(N)\). Expansion gives
\[
 \lim_{\delta\to0}\delta^{-4}d_N(AB,BA)^2=\norm{[X,Y]}_F^2/N.
\]
An exact identity follows from unitarity and cyclicity of trace:
\begin{equation}\label{eq:order}
 d_N(I,A^2B^2)^2-d_N(I,ABAB)^2
 =\frac1N\Re\tr((AB-BA)^2).
\end{equation}
Indeed \(d_N(I,U)^2=2-2\Re\tr(U)/N\); expanding the right side proves the identity. Since \(AB-BA=\delta^2[X,Y]+O(\delta^3)\) and the bracket is skew-Hermitian, the fourth-order limit of \eqref{eq:order} divided by \(\delta^4\) equals \(-\norm{[X,Y]}_F^2/N\).

For a signed controlled probe put \(K_\delta=ABA^{-1}B^{-1}\) and \(E_\pm=\exp(\pm\delta^2 Z)\), \(Z\in\mathfrak{su}(N)\). Then
\[
 \lim_{\delta\to0}\frac{d_N(K_\delta,E_-)^2-d_N(K_\delta,E_+)^2}{4\delta^4}
 =\frac1N\Re\tr([X,Y]^\dagger Z)
\]
by expanding \(K_\delta=I+\delta^2[X,Y]+O(\delta^3)\). With \(T_a=i\lambda_a/2\) in the usual SU(3) Gell-Mann convention, \([T_a,T_b]=-\sum_c f_{abc}T_c\); the bracket-norm and signed-probe limits give \(\sum_c f_{abc}^2/6\) and \(-f_{abc}/6\). Numerical checks over 28 generator pairs and 224 signed probes are included in the archive. The formal words and reference points require control; these identities do not imply autonomous reconstruction of the Lie algebra.

For comparison, with \eqref{eq:relative} and real traceless \(X,Y\),
\[
 \lim_{\delta\to0}\frac{D(I,A^2B^2)^2-D(I,ABAB)^2}{\delta^3}
 =2\langle X+Y,[X,Y]\rangle_F .
\]
The proof uses the common linear term \(2\delta(X+Y)\) and the difference \(\delta^2[X,Y]\) between the two products. For \(X=\operatorname{diag}(1,-1)\), \(Y=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)\), the limit is four. This cubic signature is a property of the chosen proximity, not an invariant of arbitrary noncompact metrics.

\section{Computational experiments and certificates}\label{sec:numerics}
\subsection{Fixed-generator rank-one radius windows}
Fix the rational elliptic moves
\[
 A=\frac15\begin{pmatrix}3&-4\\4&3\end{pmatrix},\qquad
 B=\frac15\begin{pmatrix}3&16\\-1&3\end{pmatrix}.
\]
The second is conjugate to the inverse of the first by \(\operatorname{diag}(2,1/2)\). We consider the real group using \(B\), the central twist using \(-B\), and the central quotient using \(B\). Each of the 211 radii \(\epsilon=0.05,0.055,\ldots,1.10\) was simulated for 480 steps in each model. These 633 runs used floating-point suffix matrix products to propose candidate mixed-color tails, requiring at least six repeats spanning at least 120 terminal steps. They yielded 26 distinct triples of model, transient word and candidate primitive period word. Finite repetition is not used as proof.

For the 19 candidates with hyperbolic products we use \eqref{eq:horizon} at \(E=1.1\) to bound the proof horizon. Each past relative matrix is an integer matrix divided by \(5^k\), where \(k\) is its word length, so every squared proximity is rational. In the quotient the minimizing sign is determined by the trace. Collect thresholds at each time, cancel equal thresholds of even multiplicity, and sweep the rational squared thresholds for all the valid finite test words. With the strict read inequality, the intervals are open on the left and closed on the right. This gives the entire set of valid positive radii within the cap for these specified candidate words, not a phase diagram across all possible words. Radii below or equal to the first positive threshold cannot realize a mixed word unless zero-distance contacts already produce those bits; the independent audit explicitly includes the initial interval from zero.

Table~\ref{tab:windows} and Figure~\ref{fig:windows} show the 19 windows; 186 of the grid conditions are certified, with 11 distinct least periods. Exact threshold squares, words, traces and horizons are archived. A separate exact autonomous replay (sharing the elementary integer matrix routines) reproduced all 7307 tested reads at a representative radius from each of the 19 windows, including additional periods beyond the certificate horizon. A second audit, using absolute prefix products and no contact pruning, independently reconstructs all squared thresholds from 1,628,709 relative pairs and verifies the complete intervals and exact hyperbolic horizons. Seven proposed candidates with infinite-order elliptic products were not certified; no nonperiodicity is asserted for these or other remaining grid points.

\begin{table}[!tbp]
\centering\small
\caption{Certified windows for the fixed rational moves. Bounds shown here are rounded; exact inequalities use archived rational squared thresholds. Twist means \(B\mapsto-B\) in the full group. Speeds are projected distances per step for curvature \(-1\).}
\label{tab:windows}
\begin{tabular}{lrrrr}
\toprule
Model & Transient & Period & Radius window & Speed\\
\midrule
$\SL(2,\mathbb R)$ & 20 & 37 & (0.81845464, 0.82021535] & 0.056970\\
$\SL(2,\mathbb R)$ & 248 & 37 & (0.83941131, 0.85549331] & 0.056970\\
$\SL(2,\mathbb R)$ & 0 & 2 & (0.89442719, 1.10000000] & 1.137650\\
Twist & 14 & 67 & (0.61579195, 0.70400000] & 0.048707\\
Twist & 0 & 2 & (0.89442719, 1.10000000] & 1.137650\\
$\PSL(2,\mathbb R)$ & 0 & 32 & (0.35777088, 0.39858282] & 0.063186\\
$\PSL(2,\mathbb R)$ & 0 & 41 & (0.39858282, 0.40588338] & 0.070013\\
$\PSL(2,\mathbb R)$ & 0 & 80 & (0.45662165, 0.46421914] & 0.061533\\
$\PSL(2,\mathbb R)$ & 61 & 29 & (0.54499262, 0.54890225] & 0.091748\\
$\PSL(2,\mathbb R)$ & 215 & 29 & (0.55600195, 0.56000000] & 0.091748\\
$\PSL(2,\mathbb R)$ & 13 & 29 & (0.58750070, 0.59370199] & 0.091748\\
$\PSL(2,\mathbb R)$ & 91 & 45 & (0.60963564, 0.61644445] & 0.038163\\
$\PSL(2,\mathbb R)$ & 0 & 32 & (0.62546532, 0.63233451] & 0.046622\\
$\PSL(2,\mathbb R)$ & 119 & 26 & (0.69521063, 0.70855249] & 0.028189\\
$\PSL(2,\mathbb R)$ & 177 & 26 & (0.70855249, 0.72371094] & 0.028189\\
$\PSL(2,\mathbb R)$ & 0 & 32 & (0.73806540, 0.74279271] & 0.033883\\
$\PSL(2,\mathbb R)$ & 0 & 18 & (0.78445897, 0.85072979] & 0.128272\\
$\PSL(2,\mathbb R)$ & 0 & 77 & (0.85942582, 0.86359736] & 0.072859\\
$\PSL(2,\mathbb R)$ & 0 & 2 & (0.89442719, 1.10000000] & 1.137650\\
\bottomrule
\end{tabular}
\end{table}
\begin{figure}[!tbp]
 \centering\includegraphics[width=.94\linewidth]{figures/certified_windows.pdf}
 \caption{Certified windows for three fixed-generator choices. Each line gives a radius range supporting the indicated least eventual period; endpoint symbols refer to exact bounds. Blank regions are unclassified, not necessarily nonperiodic.}
 \label{fig:windows}
\end{figure}

\subsection{Finite compact statistics and a Haar reference}
Choose
\[
 A=\operatorname{diag}\left(e^{2\pi i\sqrt2},e^{2\pi i\sqrt3},
                 e^{-2\pi i(\sqrt2+\sqrt3)}\right),\qquad
 B=\mathcal F A^{-1}\mathcal F^\dagger,
\]
where \(\mathcal F_{jk}=3^{-1/2}\exp(2\pi ijk/3)\), \(0\le j,k<3\). We simulated the full and projective models for 12000 steps at five radii (\(0.2,0.4,0.6,0.8,1.0\)). In two runs at \(\epsilon=0.6\), one per model, the 24000 total reads agreed with an independent direct-difference implementation with periodic reunitarization. Across the ten original runs the minimum recorded squared-threshold margin was approximately \(1.39\times10^{-8}\) or larger, and largest sampled unitarity defect below \(2.56\times10^{-12}\). These are numerical diagnostics, not rigorous interval arithmetic certificates.

Let \(c_t\) be the integer number of earlier centers in proximity at time \(t\). On the final 3000 steps (\(9000\le t<12000\)) estimate the pair-contact probability \(\widehat h(\epsilon)=\sum_t c_t/\sum_t t\). For two independent Haar-distributed centers the corresponding probability is identity-neighborhood Haar measure. By the Weyl integration formula \cite{woit}, for \(\SU(3)\) it is
\begin{equation}\label{eq:haar}
 h(\epsilon)=\frac{1}{6(2\pi)^2}\int_{[-\pi,\pi]^2}
 \Bigl|\prod_{i<j}(z_i-z_j)\Bigr|^2
 \mathbf1\bigl[d_3(I,\operatorname{diag}(z_i))<\epsilon\bigr]\,d\theta_1d\theta_2,
\end{equation}
where \(z_j=e^{i\theta_j}\), \(\theta_3=-\theta_1-\theta_2\). For the projective model take the minimum over central lifts. We use midpoint quadrature on grids of side length 900, 1800 and 3600, with the largest grid providing Table~\ref{tab:compact}.

\begin{proposition}[Small-ball Haar coefficient]\label{prop:small}
For the chordal neighborhood,
\[
 h_{\SU(3)}(\epsilon)\sim \frac{27}{128\sqrt3\pi}\,\epsilon^8
 \qquad(\epsilon\downarrow0).
\]
For \(0<\epsilon<\sqrt3/2\) the projective probability is exactly \(3h_{\SU(3)}(\epsilon)\).
\end{proposition}
\begin{proof}
Near the identity, squared distance is \(\tfrac13\sum_i\theta_i^2+O(\norm{\theta}^4)\), and the squared Vandermonde has leading polynomial \(\prod_{i<j}(\theta_i-\theta_j)^2\) of degree six. Set \(u=(\theta_1-\theta_2)/\sqrt2\), \(v=\sqrt{3/2}(\theta_1+\theta_2)\). The Jacobian from \((u,v)\) to \((\theta_1,\theta_2)\) has magnitude \(1/\sqrt3\) and the polynomial is \(r^6\cos^2(3\phi)/2\) in polar coordinates. To leading order the region is \(r<\sqrt3\epsilon\). Scaling to a fixed disk and dominated convergence give the coefficient
\[
 \frac{1}{6(2\pi)^2\sqrt3}\int_0^{\sqrt3}\frac{r^7}{2}\,dr
      \int_0^{2\pi}\cos^2(3\phi)\,d\phi
 =\frac{27}{128\sqrt3\pi}.
\]
Distinct central scalars have chordal distance \(\sqrt3\); their three balls are disjoint for the specified radius and have equal Haar measure by translation.
\end{proof}

\begin{table}[!tbp]
\centering\small
\caption{Compact statistics on the final 3000 steps. Old fraction is the proportion of individual contacts whose lag exceeds 3000. The Haar reference is numerical quadrature, not a theorem about the ant distribution.}
\label{tab:compact}
\begin{tabular}{lrrrrr}
\toprule
Group & $\epsilon$ & Pair contacts & Haar ref. & Old fraction & Black fraction\\
\midrule
$SU(3)$ & 0.2 & $2.63505\times10^{-6}$ & $9.88453\times10^{-8}$ & 0.0241 & 0.0250\\
$SU(3)$ & 0.4 & $1.06037\times10^{-5}$ & $2.49895\times10^{-5}$ & 0.3772 & 0.0340\\
$SU(3)$ & 0.6 & $6.19871\times10^{-4}$ & $6.26429\times10^{-4}$ & 0.7199 & 0.4903\\
$SU(3)$ & 0.8 & $6.09200\times10^{-3}$ & $6.04576\times10^{-3}$ & 0.7164 & 0.5010\\
$SU(3)$ & 1.0 & $3.42058\times10^{-2}$ & $3.42255\times10^{-2}$ & 0.7149 & 0.5010\\
$PSU(3)$ & 0.2 & $4.88912\times10^{-6}$ & $2.96536\times10^{-7}$ & 0.1623 & 0.0400\\
$PSU(3)$ & 0.4 & $5.20660\times10^{-5}$ & $7.49685\times10^{-5}$ & 0.6207 & 0.2347\\
$PSU(3)$ & 0.6 & $1.87342\times10^{-3}$ & $1.87929\times10^{-3}$ & 0.7129 & 0.4833\\
$PSU(3)$ & 0.8 & $1.80827\times10^{-2}$ & $1.81373\times10^{-2}$ & 0.7160 & 0.4883\\
$PSU(3)$ & 1.0 & $1.02733\times10^{-1}$ & $1.02677\times10^{-1}$ & 0.7140 & 0.5050\\
\bottomrule
\end{tabular}
\end{table}
\begin{figure}[!tbp]
 \centering\includegraphics[width=.94\linewidth]{figures/compact_statistics.pdf}
 \caption{Finite statistics for the compact model. (a) Ratio of pair-contact probability to the Haar reference (log scale). (b) Fraction of black reads. Horizontal reference lines indicate one and one half.}
 \label{fig:stats}
\end{figure}
At radii at least 0.6 the six ratios \(\widehat h/h\) differ from one by at most about 1.1 percent and black-read fractions are close to one half. Around 71--72 percent of individual contacts have lags over 3000 at these radii. At smaller radii the statistics deviate substantially, including an excess of contacts relative to Haar at radius 0.2. This is consistent with structured local recurrences and, at tested larger radii, a more uniform pair-contact statistic. It does not establish mixing, equidistribution, independence, a phase transition, or an infinite-time statistical limit. Integer contact counts are not directly accessible from binary reads. The Haar exponent could be a dimension probe if pair-contact statistics and a justified Haar-like distribution are available as extra information.

\FloatBarrier
\section{Discussion and open problems}
The results identify a common parity criterion behind two contrasting mechanisms. Escaping period products remove sufficiently old contacts and permit finite verification. When generators can vary, arbitrary mixed-color period lengths can be realized in the noncompact rank-one group with either hyperbolic or parabolic drift. On compact groups old geometric contacts persist and symmetry and recurrence impose even-period obstructions under explicit hypotheses. Compactness affects contact memory without classifying all read sequences.

Several problems remain. The fixed rational pair has many certified windows but no proof of infinitely many distinct periods or a complete radius classification. The compact-period theorem leaves an arithmetic boundary problem and does not decide all eventual words. A proof of a Haar-like limit is separate from the observed rates. The inverse degeneracies preclude universal recovery of escape type from binary reads; additional observations and controlled initial conditions may refine observational equivalence classes. The existence construction is robust in rank one within the indicated neighborhood bases, but other-group constructions, metric-dependent phase diagrams and non-linear covers remain open. A wider novelty audit and independent external review of the proofs and software remain desirable; no independent human peer review is claimed.

\paragraph{Data and code availability.}
The reproduction archive is publicly available at \href{https://github.com/daesaka/langton-lie-group-ant-verification}{the paper-specific GitHub repository}. It contains Python scripts, exact rational certificate data, finite read strings and aggregate contact statistics, quadrature outputs and plotting source. No external data are required for reproduction. The constructive examples and rank-one certificates use exact integer or rational proximity comparisons; candidate search, compact simulations, quadrature and plotted displacements are numerical. The archive includes the independent interval audit and reproduction instructions; all nine original JSON outputs were reproduced byte-for-byte in the review environment. Floating-point outputs need not be bitwise identical across architectures or software versions. No external human verification is claimed.

\paragraph{AI assistance.} This manuscript and the computational materials were primarily produced with AI assistance. The review and replay reported here were AI-assisted; human verification and understanding have not been confirmed.

\end{document}